\ifdefined\pdftrailerid\pdftrailerid{}\fi
\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs,geometry,xcolor,float}
\usepackage{graphicx}
\usepackage[colorlinks=true,linkcolor=teal!60!black,citecolor=teal!60!black,urlcolor=teal!60!black]{hyperref}
\newcommand{\tr}{\operatorname{Tr}}\newcommand{\id}{\mathrm{id}}
\newcommand{\EP}{\operatorname{EP}}\newcommand{\Lin}{D_{\mathrm L}}
\newcommand{\CE}{C_{\mathrm{EA}}}\newcommand{\LL}{\mathcal L}
\newcommand{\PP}{\mathcal P}
\newcommand{\I}{\mathbf 1}
\newtheorem{theorem}{Theorem}[section]\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}\newtheorem{proposition}[theorem]{Proposition}
\title{\bfseries Partition cuts and complete free-energy decay in commuting thermal memories}
\author{Mark Gladden\\[-1pt]\small EQP AI}
\date{}
\begin{document}\maketitle
\begin{abstract}
For a finite spin system with bounded commuting interactions coupled to a complete onsite logistic Davies bath at fixed positive temperature, we give a linear entropy-production inequality for every partition and every input with a quantum reference. Its rate depends on the largest block; its additive free-energy allowance depends on the norms of the interactions crossing the partition. Integration gives an explicit finite-time upper bound on entanglement-assisted classical capacity and hence vanishing capacity density along diverging waits on weighted-hyperfinite families. On lattices this recovers a storage obstruction already known from unconditional information bounds; it does not improve their lattice rate. The proof compares restricted Davies projection losses with dissipation on enlarged blocks. Only the local dynamical comparison requires commutation. No global rapid mixing or loss of every subextensive message is asserted.
\end{abstract}
\section{What survives a wait?}
Give a rectangular array of \(N\) spins to a sender. The sender may choose a highly entangled state, not just one of two magnetized phases. After a wait under autonomous thermal noise a receiver may measure the entire array, with a share of entanglement supplied before encoding. Can the sender preserve a fixed positive number of \emph{public classical} bits per site while the wait increases with \(N\)? Here capacity is an asymptotic rate: the sender and receiver share entanglement in advance and code across independent uses of the \emph{whole array}, each with the same waiting time. It is not an exact message size at a given error probability for a single array. Persistence of one bit or a small set of slow modes does not answer this question. Nor does convergence to equilibrium in each fixed volume: its time scale may diverge faster than the waiting time.

Here is the geometric reason for a negative answer in the model below. Tile the array into squares of side \(\ell\). A square can have a very poor local relaxation constant, provided the constant depends only on \(\ell\) and the microscopic parameters. Most of the free energy must then dissipate during a sufficiently long wait. What the argument cannot force to dissipate is bounded by the weight of interactions crossing square boundaries, ordinarily \(O(N/\ell)\). We first fix the squares and let time grow; only then make the squares larger. We never switch off bonds, operate a reset on the device, or impose that the initial state factor across squares.

\paragraph{Relation to previous bounds.} The low-temperature Ising converse of Goldfeld, Bresler and Polyanskiy~\cite{gbp} assumes Gibbs initialization. Additive defects in entropy factorization are established~\cite{bcr}. Capel et al.~\cite{cgkr} state the enlarged-region loss-versus-production bound (Eq.~64); their global estimate uses decay of matrix-valued conditional mutual information. We charge disjoint-partition defects to the crossing interactions and use the two-input change of measure of Junge, LaRacuente and Rouz\'e~\cite{jlr}; neither comparison method is new. The equilibrium area law~\cite{wolf} concerns a Gibbs state, not an arbitrary input with a spectator. Hyperfinite geometry is also established~\cite{fh}.

Douglas and Mghirbi distinguish two observables. Their bath-conditioned bounds~\cite{dm} concern secrecy or qubit retention. Their separate Theorem~B~\cite{dmt} bounds \emph{unconditional} mutual information with any reference at every waiting time on boxes and tori of dimension \(d\ge2\), even without commutation. The density bound is \(O((1+\log(1+t))^{-1/(d-1)})\), stronger there than our lattice corollary. Their Prop.~2.6 covers the complete logistic bath here: it contains complete Davies--Metropolis noise at a fixed rate plus a Gibbs-preserving remainder. Corollary~9.7 covers rate-one classical heat-bath updates, improving their earlier time-restricted separator estimate~\cite{dmcl}. The bounded-block adaptation of their cut argument (Sec.~9) also gives the qualitative weighted-hyperfinite obstruction; it is not their printed lattice theorem. Our distinct conclusion is the \emph{linear, pointwise} inequality~\eqref{eq:main}, with its explicit block rate and actual cut-weight defect, not priority for vanishing public information density.

In one dimension, stronger complete entropy contraction holds for uniform nearest-neighbor commuting Davies families under the gap or covariance hypotheses of Kochanowski et al.~\cite{kacr}. Gao, Guo and Wang~\cite{ggw} prove size-independent complete entropy contraction at fixed positive temperature for finite-range chains with the Chen--Kastoryano--Gily\'en sampler. This is a different generator, not a published exact-secular theorem. Our argument needs neither a global mixing hypothesis nor an identification of the two generators.

\section{Device, bath and cut}\label{sec:model}
Write \(S\) both for the site set and for its quantum register. There are \(N\) sites of common dimension \(q\). Finite-dimensional Hermitian interactions \(h_X\) define
\[
 H=\sum_Xh_X,\qquad |X|\le\kappa,\qquad
 \sup_{i\in S}\sum_{X\ni i}\|h_X\|\le J .
\]
Here \(\|\cdot\|\) is operator norm. Put \(U^+=U\cup\bigcup_{X:X\cap U\ne\varnothing}X\), \(U^{++}=(U^+)^+\), and assume \(|\{i\}^+|\le\nu\) for every site. This covers bounded-range interactions on fixed-dimensional boxes. For a family of devices \(q,J,\kappa,\nu\) and inverse temperature \(0\le\beta<\infty\) are fixed. Disorder and frustration are allowed. Commutation of the individual terms is required only where indicated. The Gibbs state is \(\sigma=e^{-\beta H}/Z\).

Use every onsite matrix unit \(A_{i,ab}=|a\rangle\langle b|_i/\sqrt q\). If \(H=\sum_E E P_E\), define the energy-increasing jump and its rate by
\[
 A_{i,ab}(\omega)=\sum_{E'-E=\omega}P_{E'}A_{i,ab}P_E,\qquad
 \gamma_\beta(\omega)=(1+e^{\beta\omega})^{-1}.
\]
With \(\mathcal D_V(\rho)=V\rho V^\dagger-\{V^\dagger V,\rho\}/2\), the Schr\"odinger generator at sites \(U\) is
\[
 \LL_U=\sum_{i\in U,a,b,\omega}\gamma_\beta(\omega)\mathcal D_{A_{i,ab}(\omega)}.
\]
Every restriction uses the \emph{full} \(H\) in the frequency decomposition. The per-site clock is not divided by \(N\). The full channel is \(\Phi_t=e^{t\LL_S}\); the Hamiltonian term \(-i[H,\cdot]\) may also be included in the full evolution. This is finite-volume exact secular dynamics, not a claim that every physical reservoir has these jumps. The rates obey \(\gamma_\beta(\omega)/\gamma_\beta(-\omega)=e^{-\beta\omega}\), so each \(\LL_U\) preserves \(\sigma\) and satisfies detailed balance.

For a disjoint partition \(\PP\) with largest block at most \(m\), define
\begin{align}
 v&=\sum_{X\text{ meeting two or more blocks}}\|h_X\|,\qquad
 v_B=\sum_{\substack{X\text{ crossing}\\ X\cap B\ne\varnothing}}\|h_X\|,\notag\\
 \Delta_{\PP}&=2\beta\Big(v+\sum_Bv_B\Big)\le 2\beta(\kappa+1)v,\qquad
 \eta_N(m)=N^{-1}\min_{\PP:\,\max |B|\le m}v . \label{eq:profile}
\end{align}
Figure~\ref{fig:cut} illustrates the cut and the two successive neighborhoods. A crossing term can be charged to at most \(\kappa\) blocks. We call a family \emph{weighted hyperfinite} here if \(\lim_{m\to\infty}\limsup_{N\to\infty}\eta_N(m)=0\). Nothing below asserts a converse for other geometries.

\begin{figure}[htbp]\centering
\includegraphics[width=.95\linewidth]{figures/cut.pdf}
\caption{A partition of a nearest-neighbor chain. Dashed links cross the partition; each enters \(v\) once and \(v_B\) once for each incident block. The brackets track one block and the two neighborhoods used in the local proof. The cuts are accounting boundaries: no coupling is removed from the bath.}\label{fig:cut}
\end{figure}

\section{Complete entropy and capacity bounds}\label{sec:main}
For an arbitrary finite reference \(R\), let \(F_R(\rho)=D(\rho_{SR}\Vert\sigma\otimes\rho_R)\), with natural logarithms. Write \(\EP_U(\rho)=-\frac{d}{ds}F_R((e^{s\LL_U}\otimes\id)\rho)|_{s=0^+}\). A singular input is interpreted by positive regularization on the support of \(\rho_R\). Define
\[
 K_m=4e^{4\beta J(\nu^2m+1)},\qquad a_m=(\nu K_m)^{-1},
 \qquad A_Q=2\log q+2\beta J .
\]
\begin{theorem}\label{thm:main}
If the interaction terms commute pairwise, for every input, reference and partition as in Section~\ref{sec:model},
\begin{equation}
 \EP_S(\rho)\ \ge\ a_m\big(F_R(\rho)-\Delta_{\PP}\big).
 \label{eq:main}
\end{equation}
In particular, the entanglement-assisted classical capacity in nats per use of the entire device obeys
\begin{equation}
 \frac{\CE(\Phi_t)}N\ \le\ A_Q e^{-a_mt}
 +2\beta(\kappa+1)\eta_N(m)(1-e^{-a_mt}). \label{eq:cap}
\end{equation}
For a weighted-hyperfinite family and every sequence \(t_N\to\infty\), \(\CE(\Phi_{t_N})/N\to0\).
\end{theorem}
The allowance is preshared entanglement, not an extra channel carrying the message. Since unassisted capacity cannot exceed assisted capacity, the conclusion includes ordinary classical communication. The order of limits matters; this is not an assertion that a global spectral gap or entropy contraction constant is independent of \(N\).

\section{The static comparison: do not cut the dynamics}
In this section the \(h_X\) need not commute. Write \(H_B=\sum_{X\subseteq B}h_X\), \(\tau_B=e^{-\beta H_B}/Z_B\), and \(Q_B\rho=\tau_B\otimes\rho_{B^cR}\). The channel \(Q_B\) is an algebraic comparator. The physical restricted relaxation has asymptotic projection \(E_B=\lim_{s\to\infty}e^{s\LL_B}\); tensoring with the reference identity is understood. The limit exists by finite-dimensional detailed balance. Its Heisenberg counterpart is the state-preserving conditional expectation onto the fixed algebra. Two standard facts~\cite{bcr,jlr} will be used: the algebra is the commutant of all retained jumps and their adjoints; and, for a faithful fixed state \(\xi\),
\begin{equation}
 D(\rho\Vert\xi)=D(\rho\Vert E_B\rho)+D(E_B\rho\Vert\xi).
 \label{eq:chain}
\end{equation}
For example, in the finite-algebra block form of such an expectation, each sector keeps one matrix factor and puts the complementary factor in its prescribed density. For two faithful fixed densities the complementary factors in each sector coincide. The difference of their logarithms therefore acts only on the retained factors and belongs to the fixed algebra. Its pairing with \(\rho-E_B\rho\) is zero, giving~\eqref{eq:chain}. The same argument works with an untouched reference.

\begin{lemma}\label{lem:static}
For the full-Hamiltonian restricted projections,
\[
 \sum_{B\in\PP}D(\rho\Vert E_B\rho)\ge F_R(\rho)-\Delta_{\PP}.
\]
\end{lemma}
\begin{proof}
For each \(i\in B\), summing its jumps over \(\omega\) recovers each full matrix unit. Commutation with them forces every fixed observable to act trivially on \(B\). Thus \(Q_B\) preserves its expectation and \(E_BQ_B\rho=E_B\rho\), even though \(Q_B\sigma\) need not be \(\sigma\). By~\eqref{eq:chain} and data processing under \(E_B\),
\[
 D(\rho\Vert E_B\rho)=F_R(\rho)-F_R(E_B\rho)
 \ge F_R(\rho)-F_R(Q_B\rho).
\]
Let \(V_B\) be the sum of crossing terms that meet \(B\). In the free-energy difference, all terms disjoint from \(B\) cancel. The Gibbs logarithm for \(H_B\) collects the internal terms exactly:
\[
 F_R(\rho)-F_R(Q_B\rho)
 =D(\rho\Vert\tau_B\otimes\rho_{B^cR})+
 \beta\tr[(\rho-Q_B\rho)V_B].
\]
The last summand is at least \(-2\beta v_B\), since the trace norm of a difference of two states is at most two.

Set \(H_0=\sum_B H_B\), \(\sigma_0=\bigotimes_B\tau_B\).
In any order of the blocks, conditioning on all other blocks cannot raise conditional entropy relative to conditioning only on the preceding ones. The chain rule therefore gives \(\sum_B S(B|B^cR)\le S(S|R)\). Expanding the block relative entropies and summing yields at least \(D(\rho\Vert\sigma_0\otimes\rho_R)\). Finally \(\|H-H_0\|\le v\); by the Gibbs variational principle \(|\log Z-\log Z_0|\le\beta v\), valid even when the operators do not commute. Hence the last relative entropy is at least \(F_R(\rho)-2\beta v\). Adding the previous errors gives exactly~\eqref{eq:profile}.
\end{proof}
The use of the \emph{full} log Gibbs operator in the proof is important. In the two-spin example \(H=10(ZI+IZ)+0.1XX\), \(\beta=1\), the isolated-block probability of spin 0 is \(p_0^0=e^{-10}/(2\cosh10)\). Diagonalizing the even and odd parity sectors gives
\[
 p_0=\frac{\cosh h-(20/h)\sinh h+\cosh(0.1)}
 {2(\cosh h+\cosh(0.1))},\qquad h=\sqrt{400.01}.
\]
Then \(\log(p_0/p_0^0)>8\), far greater than \(2\beta\|0.1XX\|=0.2\). Thus the full-state partition comparison cannot simply be replaced by a bound of the same size on the marginal log density.

This comparison contains no assertion about the time it takes the restricted channel to reach \(E_B\). For noncommuting interactions its jumps need not act near \(B\), and convergence of each finite bath does not give a uniform local rate.

\section{A local dynamical comparison with a spectator}\label{sec:local}
Now assume pairwise commutation. Fix \(B\), set \(A=B^+\), \(K=B^{++}\), and use a spectator \(W=(S\setminus K)R\). The orbit \(e^{isH}A_{i,ab}e^{-isH}\) is generated solely by terms meeting \(i\): all other terms commute both with the matrix unit and those meeting \(i\). Consequently jumps at \(i\) are supported on \(\{i\}^+\), with \(|\omega|\le2J\). Every term meeting \(i\in A\) lies within \(K\); using \(H_K\) yields exactly the same orbit and frequencies. Each term omitted from \(H_K\) commutes with every such jump, so its expectation is conserved. Thus \(\LL_A\) acts only on \(K\) and its entropy production computed using \(\tau_K\otimes\I_W\) agrees with \(\EP_A\): omitted energy terms and the logarithm of the reference marginal contribute zero. Likewise \(E_B\) acts only on \(A\).

\begin{lemma}\label{lem:local}
For every reference and state,
\(D(\rho\Vert E_B\rho)\le K_m\,\EP_A(\rho)\).
\end{lemma}
\begin{proof}
Use the unnormalized identity on the spectator in the congruence
\[
 \Gamma(X)=(\tau_K^{1/2}\otimes\I_W)X(\tau_K^{1/2}\otimes\I_W),
 \qquad X=\Gamma^{-1}(\rho).
\]
Write \(\lambda_\pm\) for the extreme eigenvalues of \(\tau_K\), with \(\lambda_+\) the larger. In general \(X\) is positive and \emph{not} trace one. Use \(\Lin(X\Vert Y)=\tr X(\log X-\log Y)+\tr(Y-X)\) for positive operators.

\smallskip\noindent\textit{Compare entropy losses.}
Let \(E_B^0\) be the tracial fixed-algebra expectation obtained by assigning rate one to the same adjoint-closed family of jumps. Its range as an operator map is the common commutant. Consequently \(Y=E_B^0 X\) is fixed in the Heisenberg picture of \(\LL_B\); detailed balance intertwines the Heisenberg and Schr\"odinger actions through \(\Gamma\), so \(\Gamma Y\) is a positive fixed operator. Apply~\eqref{eq:chain} to its normalization and then restore the trace terms in \(\Lin\), whose residual is nonnegative. Applying data processing to the completely positive trace-nonincreasing map \(\Gamma/\lambda_+\) gives
\begin{equation}
 D(\rho\Vert E_B\rho)\le\Lin(\Gamma X\Vert\Gamma Y)
 \le\lambda_+\Lin(X\Vert E_B^0X). \label{eq:loss}
\end{equation}
For the second inequality one can complete the trace-nonincreasing map by a scalar flag and discard the nonnegative scalar relative entropy. The factors of \(\lambda_+\) follow from homogeneity.

\smallskip\noindent\textit{Compare tracial dynamics.}
Write \(T_i X=q^{-1}\I_i\otimes\tr_i X\), and \(T_A=\prod_{i\in A}T_i\). On the positive input \(X\), each \(T_i-\id\) dissipates at least \(\Lin(X\Vert T_iX)\): its tracial production is the sum of the forward and reverse relative entropies. Conditional strong subadditivity then gives \(\sum_{i\in A}\Lin(X\Vert T_iX)\ge\Lin(X\Vert T_A X)\) (first normalize \(X\), then rescale). Since \(E_B^0\) acts within \(A\) and is unital, \(T_A X\) is fixed by \(E_B^0\). Its tracial Pythagorean identity gives \(\Lin(X\Vert T_A X)\ge\Lin(X\Vert E_B^0X)\).

The generator \(\sum_{i\in A}(T_i-\id)\) has jumps \(A_{i,ab}\). Average its Hamiltonian-conjugated generator in Ces\`aro time: unequal-frequency cross terms disappear and what remains is the unital Davies generator \(\mathcal U_A\) with coefficient one at every frequency. Tracial entropy production is linear in this average; \(E_B^0\) is covariant because each jump transforms by a phase. Apply the preceding bound to each orbit point and use unitary invariance on the right. This proves
\begin{equation}
 \EP_{\mathcal U_A}^{\rm tr}(X)\ge\Lin(X\Vert E_B^0 X).
 \label{eq:tr}
\end{equation}

\smallskip\noindent\textit{Restore the Gibbs weight.}
The actual bath production is evaluated at \(\rho=\Gamma X\), not at \(X\). The positive-input entropy-production comparison of Junge, LaRacuente and Rouz\'e~\cite[Prop.~3.7, calculation preceding it, and Sec.~4]{jlr} says the following in our convention: if modular eigenoperator jumps have paired coefficients \(b_j e^{-u_j/2}\), \(u_{j^*}=-u_j\), \(b_j=b_{j^*}\), the production at \(\Gamma X\) dominates the tracial production at \(X\) with coefficients \(b_j\), multiplied by \(\lambda_-\min_j e^{-|u_j|/2}\). This uses no lower bound on the tracial entropy constant. In the proof one writes the production as a sum of positive commutator quadratic forms in \(\Gamma([V_j,X])\). The weighted logarithmic-mean operator is at most \(e^{|u_j|/2}\) times the unweighted one; monotonicity of its inverse metric under the trace-nonincreasing map \(\lambda_-\Gamma^{-1}\) supplies \(\lambda_-\). These two comparisons are termwise; neither requires a trivial commutant. Tensoring with the identity on \(W\) leaves the extremal eigenvalue factors unchanged.

With our energy-increasing convention, \(\tau_K V_j\tau_K^{-1}=e^{-\beta\omega}V_j\), so \(u_j=\beta\omega\) and \(b_j=(2\cosh(\beta\omega/2))^{-1}\ge[2\cosh(\beta J)]^{-1}\). Grouping a jump with its adjoint yields a unital tracial pair with nonnegative production. We can therefore replace each symmetric weight \(b_j\) by its common lower bound; this does not assert stationarity for an unpaired jump. As \(|\omega|\le 2J\), we obtain
\begin{equation}
 \EP_A(\Gamma X)\ge
 \frac{\lambda_-e^{-\beta J}}{2\cosh(\beta J)}\,\EP_{\mathcal U_A}^{\rm tr}(X).
 \label{eq:restore}
\end{equation}
Combining~\eqref{eq:loss}--\eqref{eq:restore} bounds the loss by
\((\lambda_+/\lambda_-)\,2e^{\beta J}\cosh(\beta J)\,\EP_A(\rho)\).
The eigenvalue ratio is at most \(e^{2\beta J|K|}\), since
\(\|H_K\|\le J|K|\). Finally \(|K|\le\nu^2m\), so the displayed coefficient is at most the stated \(K_m\).
\end{proof}

\begin{figure}[htbp]\centering
\includegraphics[width=.96\linewidth]{figures/inputs.pdf}
\caption{Read clockwise from the upper left. Each arrow bounds the quantity at its tail by the one at its head, with the multiplier shown. Here \(c=\lambda_-e^{-\beta J}/[2\cosh(\beta J)]\). Only the left column is evaluated at the physical state; the right uses its positive, generally unnormalized preimage. The spectator is untouched throughout.}\label{fig:inputs}
\end{figure}

\paragraph{Why two inputs?} A one-spin diagnostic rules out the shortcut of replacing both arguments in~\eqref{eq:restore} by the same density matrix. For \(H=Z=\operatorname{diag}(1,-1)\), \(\beta>0\), the complete thermal projection resets to \(\sigma_\beta\); its tracial counterpart resets to \(\I/2\). At \(\rho=\I/2\) the thermal loss is \(\log\cosh\beta>0\) but the tracial loss vanishes. At \(\rho=\sigma_\beta\) the thermal production vanishes but the tracial production is positive. Thus a same-input multiplicative estimate in either required direction cannot hold in general. Figure~\ref{fig:inputs} traces the valid comparison. This explains why we use the change of variable explicitly rather than same-input intermediate estimates as written in Eqs.~(65)--(66) of~\cite[Lemma B.6]{cgkr}; the diagnostic does not disprove that work's final local comparison or sampling conclusions.

\section{From dissipation to public capacity}\label{sec:conseq}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
Every site occurs in at most \(\nu\) of the enlarged blocks: a block whose enlargement contains \(i\) meets \(\{i\}^+\), and the blocks are disjoint. Each site's production is nonnegative by stationarity and data processing. Summing Lemma~\ref{lem:local} and applying Lemma~\ref{lem:static} proves~\eqref{eq:main}. Under the full evolution,
\[
 F_R(\rho_t)\le e^{-a_mt} F_R(\rho_0)+(1-e^{-a_mt})\Delta_{\PP}
\]
by integration of the differential inequality. A Hamiltonian commutator adds zero: entropy is invariant along unitary orbits and \([H,\log\sigma]=0\). The bound extends from faithful inputs by mixing with a faithful product state on the support of \(\rho_R\) and continuity of the integrated estimate.

The input-independent ceiling \(F_R(\rho_0)\le A_QN\) follows from
\(-S(S|R)\le N\log q\), \(\|H\|\le JN\), and \(\log Z\le N\log q+\beta JN\).
At the output \(F_R(\rho_t)=I(R:S_t)+D(\rho_{S,t}\Vert\sigma)\).
The entanglement-assisted coding theorem~\cite{bsst} identifies \(\CE(\Phi_t)\) with the maximum of this mutual information over input purifications. The bound was uniform even over mixed inputs and references. Choose a partition attaining \(N\eta_N(m)\); replacing its defect by the upper bound in~\eqref{eq:profile} proves~\eqref{eq:cap}. With \(m\) fixed, the volume term vanishes along every \(t_N\to\infty\). The remaining limit superior is at most \(2\beta(\kappa+1)\limsup_N\eta_N(m)\); now let \(m\to\infty\).
\end{proof}

\newpage
For a one-use unassisted ensemble, apply the entropy estimate to each code state without a reference. For the output ensemble the identity
\[
 \sum_j p_jD(\rho_j\Vert\sigma)=
 \chi(\{p_j,\rho_j\})+D\!\left(\sum_jp_j\rho_j\,\middle\|\,\sigma\right)
\]
gives the smaller volume prefactor \(A_C=\log q+2\beta J\) for the one-use Holevo quantity. We do not assert this prefactor for regularized unassisted capacity. Figure~\ref{fig:bound} instead depicts the assisted bound.

\begin{figure}[H]\centering
\includegraphics[width=.93\linewidth]{figures/bound.pdf}
\caption{The shape of the bound in~\eqref{eq:cap}, not a measured or achievable memory curve. Dividing by \(A_Q\) gives \(e^{-s}+\delta(1-e^{-s})\), where \(s=a_mt\) and \(\delta=2\beta(\kappa+1)\eta_N(m)/A_Q\). Dotted lines mark the two illustrative cut allowances; neither is a lower bound on information retained. Changing block size changes the physical time represented by one horizontal unit.}\label{fig:bound}
\end{figure}

\begin{corollary}[Lattice boxes]
On growing regular \(d\)-dimensional boxes with bounded interaction range,
\[
 \limsup_{N\to\infty}\CE(\Phi_t)/N=O((\log t)^{-1/d})\qquad(t\to\infty).
\]
\end{corollary}
\begin{proof}
Cut into cubes of side about \(\ell\), allowing shortened edge blocks. The fraction of sites within interaction range of an internal cut is \(O(1/\ell)\); summing the onsite norm bound there controls \(v/N\). Since \(m=O(\ell^d)\),~\eqref{eq:cap} is bounded by \(A_Q\exp[-c_0t\exp(-c_1\ell^d)]+c_2/\ell\), with positive constants enlarged if necessary. For fixed large \(t\) choose \(\ell=\lfloor(\log(1+t)/(2c_1))^{1/d}\rfloor\) and then let the boxes grow. The first term decays faster than the second.
\end{proof}
Conversely stated as an upper bound on lifetime at fixed requested density \(r>0\), take \(\ell\ge 2c_2/r\): a retention time with \(\CE/N\ge r\) must be at most \(\exp[O(r^{-d})]\log(O(1/r))\) for small \(r\) in boxes that fit the chosen blocks. Neither estimate is asserted sharp. A very long lived single bit or qubit is consistent with this result.

\section{Classical heat-bath counterpart}\label{sec:cl}
The classical analogue gives both a direct proof and an exact interpretation of the additive error. Use the same energy assumptions with real functions \(h_X\), Gibbs law \(\pi\), and the continuous-time dynamics that independently attempts an exact conditional resampling at each site at rate one. This is not an identification with the restriction of every quantum bath to diagonal states. Write \(D_B(\mu)=\mathbb E_{\mu_{B^c}} D(\mu_{B|B^c}\Vert\pi_{B|B^c})\).
\begin{proposition}
For a partition into \(b\) blocks, the smallest additive constant in
\(\sum_BD_B(\mu)\ge D(\mu\Vert\pi)-\delta\) over all laws \(\mu\) is
\[
 \delta_*=\max_x\left\{(b-1)\log\pi(x)-\sum_B\log\pi_{B^c}(x_{B^c})\right\}\le\Delta_{\PP}.
\]
For the rate-one heat bath, the classical capacity at time \(t\) satisfies
\[
 N^{-1}\max_{\mu_{X_0}}I(X_0:X_t)
 \le (\log q+2\beta J)e^{-\alpha_mt}
   +(\Delta_{\PP}/N)(1-e^{-\alpha_mt}),\qquad
 \alpha_m=e^{-(4m+2)\beta J}.
\]
\end{proposition}
\begin{proof}
Expansion of the entropy difference \(D(\mu\Vert\pi)-\sum_BD_B(\mu)\) gives the expectation of the bracket minus \(\sum_B S_\mu(B^c)-(b-1)S_\mu(S)\). The latter is nonnegative by the entropy chain rule and conditioning, and vanishes at point masses. A point mass maximizing the bracket therefore saturates. To compare with the energy error, replacing each conditional of \(\pi\) by the isolated block Gibbs law changes its log density by at most \(2\beta v_B\). Likewise the product of the isolated block laws has log density within \(2\beta v\) of \(\log\pi\). Apply conditional subadditivity to that product reference as in Lemma~\ref{lem:static}.

For the dynamics fix an exterior configuration \(\zeta\). Write \(u\) for the uniform product law on \(B\). The conditional equilibrium law \(p=\pi_{B|\zeta}\) has \(e^{-2\beta Jm}\le p/u\le e^{2\beta Jm}\), and its resampling probability of any single proposed value is at least \(e^{-2\beta J}/q\). Thus the conditional entropy Dirichlet form for \(f=\mu_{B|\zeta}/p\) dominates that of the uniform resampler by \(e^{-2\beta J(m+1)}\), term by term, since each factor \((f(x)-f(y))(\log f(x)-\log f(y))\ge0\). Product entropy tensorization bounds that uniform form below by \(\mathrm{Ent}_u(f)\). The variational identity
\[
 \mathrm{Ent}_p(f)=\inf_{c>0}\mathbb E_p[f\log(f/c)-f+c]
\]
and nonnegativity of the integrand give \(\mathrm{Ent}_p(f)\le e^{2\beta Jm}\mathrm{Ent}_u(f)\).
Averaging over the current exterior marginal and then summing blocks proves \(-\partial_t D(\mu_t\Vert\pi)\ge\alpha_m(D(\mu_t\Vert\pi)-\Delta_{\PP})\). No physical conditional dynamics outside a block was substituted. Integrate for each point-mass input; \(D(\mu_0\Vert\pi)\le N(\log q+2\beta J)\). Finally \(\mathbb E_{X_0}D(p_{X_t|X_0}\Vert\pi)=I(X_0:X_t)+D(p_{X_t}\Vert\pi)\) gives the assertion for any code distribution.
\end{proof}

\section{Finite checks and boundaries}
The editable supplement includes both replay scripts and their outputs under \path{calculations/}. For Table~\ref{tab:checks}, \path{replay_quantum.py} (seed 900901, \(\beta=1.3\)) writes \path{quantum_static.json}. Each of two four-spin Hamiltonians has 100 full-rank inputs, half with a qubit reference. The script rounds energy differences to nine decimal places, groups transitions within \(2\cdot10^{-9}\) of each rounded frequency, and uses a relative nullspace cutoff of \(10^{-9}\). It also writes \path{quantum_comparisons.json}. These are finite diagnostics, not substitutes for the proofs.
\begin{table}[H]\centering\small
\begin{tabular}{@{}lrr@{}}\toprule
Static diagnostic & Commuting & Noncommuting\\\midrule
Minimum margin in Lemma~\ref{lem:static} & 0.9504 & 1.2915\\
Maximum absolute Pythagorean error & \(2.1\cdot10^{-14}\) or less & \(4.1\cdot10^{-10}\) or less\\
\bottomrule\end{tabular}
\caption{Saved four-qubit controls. Both families test only the static inequality here.}\label{tab:checks}
\end{table}
For a classical eight-spin ring with two four-spin blocks, total cut norm \(0.02\), and \(\beta=1.5\), the geometric allowance is \(0.18\). The exact optimal defect is \(0.0361282\) to the precision shown, attained by the maximizing point mass; all 100 sampled laws have initial relative entropy above the allowance, a nonvacuity check rather than a test of optimality. The file \path{replay_classical.py} (seed 910092) writes \path{classical_cut.json}, which includes all fields and bonds. The two crossing bond coefficients are each \(+0.01\). The point-mass comparison uses absolute tolerance \(10^{-10}\).

On the commuting generator, 60 further states (half with a reference) give 120 transformed-input comparisons, one per block and state. No tested entropy-loss, unital-comparison or thermal-production inequality had a negative margin. For the one-qubit diagnostic at \(\beta=1.3\), the thermal loss at \(\I/2\) is approximately \(0.678498\); with the infinite-temperature rate normalization \(\gamma_0=1/2\), the zero-\(\beta\) production at \(\sigma_\beta\) is approximately \(0.560120\). The unit-rate unital comparator in the proof has twice that normalization.

Full Hamiltonians, numerical thresholds and commands are listed in \path{calculations/README.md}. The output SHA-256 prefixes, in the order static, transformed, classical, are \texttt{31ed6c563664}, \texttt{f0605dec2a56}, and \texttt{2bfee3a5e3a0}; \path{calculations/SHA256SUMS} gives all 64 digits and identifies both scripts.

The static cut bound does not prove an exterior-volume-independent dynamical estimate without commutation. Replacing the modular orbit by a finite-time light cone does not justify an exact-frequency bound. Likewise, incomplete couplings may preserve quantities which our complete bath does not. We give no achievability construction, no exclusion of finite-bit storage, no lifetime converse for non-hyperfinite graphs, and no global rapid-mixing result.

\paragraph{AI disclosure.} Mark Gladden directed the research at EQP AI, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra models and generative AI assisted with mathematical derivations, literature analysis, critique, figures, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.

\end{document}